\documentclass[10pt,letterpaper]{article}
\usepackage{qipreprint}
\RequirePackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,enumitem,xcolor,fancyhdr}
\newcommand{\preprinttitle}[1]{%
  \thispagestyle{opening}
  {\raggedright\color{ink}\bfseries\fontsize{17.28}{20}\selectfont #1\par}
  \vspace{7pt}
  {\large Lucas Huff\par}
  {\small\sffamily\color{slate}December 14, 2026\par}
  \vspace{11pt}}
\preprintinfo{Quantum Pseudo-Telepathy with Bound Entanglement}
  {Quantum Pseudo-Telepathy with Bound Entanglement}
  {Finite nonlocal games and partial-transpose-invariant entanglement}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}

\newcommand{\Q}{\mathbb Q}
\newcommand{\id}{I}
\newcommand{\T}{\mathsf T}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\ket}[1]{\lvert #1\rangle}

\newcommand{\rankone}[1]{\mathcal R(#1)}
\newcommand{\arr}[1]{\begin{pmatrix}#1\end{pmatrix}}

\newcommand{\suc}{\succeq}
\newcommand{\pre}{\preceq}
\newcommand{\ra}{\rho_{\mathrm T}}
\newcommand{\res}{\varrho}
\newcommand{\board}{\mathcal B}
\newcommand{\ques}{\mathcal Q}
\newcommand{\ans}{\mathcal A}
\newcommand{\bb}[1]{\{0,\ldots,#1-1\}}
\newcommand{\idx}[1]{[#1]}
\newcommand{\pt}{\Gamma}
\newcommand{\tp}{\otimes}
\newcommand{\Lcode}[1]{{\small\ttfamily #1}}
\newcommand{\refpaper}[2]{\href{https://arxiv.org/abs/#1}{arXiv:#1}#2}
\newcommand{\guide}[1]{\textbf{\color{ink}#1}\enspace}
\newcommand{\captext}[2]{\par{\small\textbf{\color{teal}Figure #1.}\enspace #2\par}}
\begin{document}
\preprinttitle{Quantum Pseudo-Telepathy\\[1pt]with Bound Entanglement}
\begin{abstract}
We construct a finite two-player nonlocal game in which bound
entanglement permits perfect play. Two players sharing 964 copies of
the two-qutrit Tiles state win on every question pair with probability
one, without communication or filtering. Every classical strategy loses
with positive probability, even with shared randomness.
Each player receives a list and selects one position on it. The players
win if their selections differ. With independent uniform questions,
the optimal classical winning probability is \(1-N^{-2}\), where
\(N\) is the number of lists per player.
We arrange the copies in blocks of four so that a collision would require
a product outcome of probability zero. A bound on two inverse frame
operators yields explicit local measurements with rational entries.
Lean proofs establish the separation, the optimal classical value and
a bound on singlet overlap after local filtering.
\end{abstract}

\section{The separation}\label{sec:result}
V\'ertesi and Brunner \cite{VB} showed that a bipartite bound entangled
state can violate a Bell inequality. Perfect play asks for a stronger
separation. Every losing event must have probability zero, although no
classical strategy can avoid them all. We construct a game with this
property in which the referee need only compare the two selected positions.

\begin{theorem}[Main separation]\label{thm:main}
Let
\[
       N=\binom{241}{121}10^{4840},\qquad d=3^{964}.
\]
The one-round bipartite game of Section~\ref{sec:game} has \(N\) questions and
\(9801\) answers per player. For independent uniform questions its classical and
finite-dimensional quantum values satisfy
\[
       \omega_{\rm c}=1-N^{-2}<1,\qquad \omega_{\rm q}=1.
\]
The latter value is attained on \(\C^d\tp\C^d\) by the unfiltered state
\(\res=\ra^{\tp 964}\) of Section~\ref{sec:tiles}, with the tensor factors grouped by
party. It is entangled and invariant under either partial transpose,
hence undistillable by the Horodecki criterion \cite{HHH}.
The local measurements have rational real entries. Conditional on \emph{every}
question pair the players win with probability one, without communication or
postselection.
\end{theorem}

Here \(N\approx 1.81\times 10^{4911}\) and the classical loss is
\(N^{-2}\approx 3.05\times 10^{-9823}\). For any prescribed question
to Alice, a deterministic strategy can confine its only loss to a
single pair containing that question. Removing any one question from
either player's menu therefore permits perfect classical play.

The count of 964 copies is a sufficient bound.
Lean establishes both partial-transpose identities and bounds the
singlet overlap by \(1/2\) for the filter outputs of
Section~\ref{sec:bound}. The argument there relates these filters to
local operations and classical communication.

\newpage
\section{The game and the classical obstruction}\label{sec:game}
\subsection{A referee defined by finite sets}
Write \(\idx n=\bb n\). The board of \(150625\) positions is
\(\board=\idx{241}\times\idx5^4\). A position specifies a block and a word of four
letters. Each player receives a question \(q\in\ques\) constructed as follows.
\begin{enumerate}
\item Choose a subset of \(121\) distinct blocks from \(\idx{241}\). List the blocks in
increasing order.
\item At each chosen block choose a rooted tree of depth four. At every internal
node choose a three-element subset of \(\idx5\) and put its labels on the outgoing
edges in increasing order. The child labels may depend on the entire prefix.
\end{enumerate}
The leaves in a block are the \(3^4=81\) words read along paths. There are
\(1+3+9+27=40\) internal nodes, and \(\binom53=10\) choices at each. Thus there
are \(10^{40}\) trees per chosen block and exactly \(N\) questions. Choices attached
to nodes that do not belong to the tree are not part of the data.

An answer \(a=(i,d_0,d_1,d_2,d_3)\) belongs to the common alphabet
\(\ans=\idx{121}\times\idx3^4\). Follow block rank \(i\) and then child ranks
\(d_0,\ldots,d_3\), all counted from zero. Let \(z(q,a)\) be the resulting board
point. The map \(a\mapsto z(q,a)\) is injective because distinct block ranks give
different blocks and two paths first diverge at differently labelled edges.
In particular each list \(Z(q)=z(q,\ans)\) has \(121\cdot81=9801\) members.
The fixed binary payoff is
\begin{equation}\label{eq:win}
       V(q,r,a,b)={\bf1}\{z(q,a)\ne z(r,b)\}.
\end{equation}
The referee draws \(q,r\) independently and uniformly. Alice sees only \(q\) and
Bob sees only \(r\). Equal answer \emph{ranks} on different questions need not
denote the same position.

\begin{center}
\includegraphics[width=.96\linewidth]{question.pdf}
\end{center}
\captext{1}{An example with block rank \(1\) and path ranks \((2,0,1,1)\).
The upper row at each slot gives its three available letters. The lower row gives
their ranks. The selected word is \(4032\).}

\subsection{Why a deterministic strategy must collide}
\begin{lemma}[Monochromatic question]\label{lem:mono}
Every two-coloring of \(\board\) is constant on \(Z(q)\) for some question \(q\).
\end{lemma}
\begin{proof}
In each block color the leaves of the full five-branching depth-four tree by the
given colors of the words. Color each parent by the majority color of its five
children, working up to the root. Retain three children of the parent's color at
every retained node. Descending from the root now gives an allowed question tree
with all leaves of the root color. At least \(121\) of the \(241\) roots have the
same color. Choose any \(121\) of them with the retained trees.
\end{proof}

\begin{proposition}\label{prop:classical}
For every pair of functions \(f,g:\ques\to\ans\),
\(\sum_{q,r} V(q,r,f(q),g(r))\le N^2-1\). Shared randomness and independent
local coins cannot improve the uniform success bound \(1-N^{-2}\).
\end{proposition}
\begin{proof}
Mark a board point red exactly when it equals \(z(r,g(r))\) for some \(r\).
By Lemma~\ref{lem:mono} a question is monochromatic. It cannot be entirely
blue, since Bob selects a red member on that very question. On an entirely red
question \(q\), Alice's position \(z(q,f(q))\) is Bob's position on some question
\(r\). The pair \((q,r)\) loses. Every such pair has probability \(N^{-2}\).

For completeness, take any probability space \((\Omega,\mu)\) for a shared seed,
independent of the questions. Conditional on seed \(s\), let the responses have
local distributions \(p_s(a\mid q)\), \(h_s(b\mid r)\). Assume their entries
are measurable, nonnegative and sum to one on each input. For fixed \(s\) the
product distribution is a mixture of deterministic table pairs with weights
\[
  \lambda_s(f,g)=\prod_q p_s(f(q)\mid q)\prod_r h_s(g(r)\mid r).
\]
Their sum is one by expanding products of sums. Restricting to
\(f(q)=a,\ g(r)=b\) in the sum gives \(p_s(a\mid q)h_s(b\mid r)\). Average
the deterministic inequality with these weights, divide by \(N^2\), and integrate
over \(\mu\). Every integrand is bounded and all response sums are finite.
This covers arbitrary pre-shared correlations by including them in the seed.
\end{proof}

The choice of a monochromatic question in the proof can depend on the tables.
The family of questions, their sampling law and the payoff \eqref{eq:win} are
fixed first. This order of quantifiers will also matter in the support game.

\subsection{A strategy that loses only once}\label{sec:sharp}
The preceding upper bound is exact. In fact, prescribe any one question \(q\) for Alice.
There are a question \(r\) for Bob and deterministic tables \(f,g\) such that
\[
  z(x,f(x))=z(y,g(y))\quad\Longleftrightarrow\quad (x,y)=(q,r).
\]
In particular the classical value is \(1-N^{-2}\). Removing \emph{any one} question
from either player's domain permits a perfect deterministic strategy. For Bob's side
exchange the roles of the players. This minimality concerns deletion from the fixed
game, with the answers and rule left unchanged.

\begin{proof}
We work up from single subsets to the whole tree. A node uses \(m\) of \(2m-1\)
labels. At a bottom node fix Alice's exceptional subset \(S\), choose \(c\in S\)
and put \(T=S^{\rm c}\cup\{c\}\). This is an allowed subset of size \(m\).
On input \(X\ne S\) Alice chooses a label of \(X\setminus S\). Such a label
exists by equal cardinality. On \(S\) she chooses \(c\). Bob does the same with
\(T\) in place of \(S\). Since \(S\cup T\) contains all labels, any label chosen by
both players must be \(c\), which they choose only on \(S,T\), respectively.

For the induction, a question consists of a subset and one child question at each
of its labels. Fix Alice's exceptional question \((S,(u_k)_{k\in S})\) and form
\(c,T\) as above. Extend \(u_k\) to all labels using arbitrary allowed questions.
For each label \(k\), the induction hypothesis gives Bob's exceptional child
question \(v_k\) and a pair of local child tables. Their outputs coincide exactly
on inputs \(u_k,v_k\). Bob's exceptional parent question is
\((T,(v_k)_{k\in T})\). These choices and the following rules are fixed in advance.

On input \((X,(x_k)_{k\in X})\), Alice first looks for a label \(k\in X\) with
\(x_k\ne u_k\). If there is one she uses it. Otherwise she uses the bottom-node
rule for \(X,S,c\). In either case she follows her child table at the chosen
label. Bob applies the same prescription with \(T,v\). All ties may be broken
by the fixed label order. Each choice is reported by its rank in the input list.

A collision requires the same label \(k\) and a child collision. Thus the chosen
child inputs were exactly \(u_k,v_k\), so neither player used the first option.
The bottom-node argument forces \(X=S\), Bob's subset \(T\), and \(k=c\).
Because the first option was unavailable, \emph{all} child inputs on both
subsets were the prescribed ones. Conversely the exceptional questions lead
both players to \(c\) and to the exceptional child pair there. This proves the
induction. Apply it at four levels with \(m=3\), then once with \(m=121\).
\end{proof}

\subsection{Quantum conventions}
A density matrix on finite-dimensional complex Hilbert spaces is positive
semidefinite with trace one. We write \(X\pre Y\) if \(Y-X\) is positive
semidefinite, \(X^*\) for the adjoint and \(\rankone x=xx^*\) for a column \(x\).
A positive operator valued measure (POVM) is a finite family of positive
semidefinite effects summing to the identity. Given a shared state \(R\), local
POVMs \((E_{q,a})_a,(H_{r,b})_b\) yield
\begin{equation}\label{eq:born}
  p(a,b\mid q,r)=\tr\bigl((E_{q,a}\tp H_{r,b})R\bigr).
\end{equation}
For \(X,Y\suc0\), cyclicity gives
\(\tr(XY)=\tr(X^{1/2}YX^{1/2})\ge0\), a real number even if \(X,Y\) do
not commute. Positivity of tensor products follows by factoring each positive
matrix as \(B^*B\). Completeness and trace one give normalization. Summing over
Bob replaces \(H_{r,b}\) by \(\id\), removing \(r\). The other marginal is
analogous. Thus these are nonsignaling distributions. The uniform score of any
behavior \(p\) is
\[
   \mathcal S_V(p)=\frac1{N^2}\sum_{q,r}\sum_{a,b}
      V(q,r,a,b)p(a,b\mid q,r).
\]
Classical and quantum values are the suprema of this score over the respective
strategies. A perfect strategy has score one. Under this full-support sampling law
that is equivalent to winning with certainty on each question pair.

\section{The two-qutrit resource}\label{sec:tiles}
Use the standard real coordinate vectors \(e_0,e_1,e_2\) in \(\C^3\).
For words the letters always range over \(J=\idx5\). The local columns of
the Tiles unextendible product basis of Bennett et al.\ \cite{Tiles} are given
here before normalization.
\begin{equation}\label{eq:u}
\begin{array}{c|ccccc}
 j&0&1&2&3&4\\ \hline
 u_j&e_0&e_0-e_1&e_2&e_1-e_2&e_0+e_1+e_2\\
 v_j&e_0-e_1&e_2&e_1-e_2&e_0&e_0+e_1+e_2
\end{array}
\end{equation}
Write \(z_j=u_j\tp v_j\), \(m_j=\|z_j\|^2\). The first four columns are
differences of coordinate vectors on disjoint dominoes of the \(3\)-by-\(3\)
array. The last is the all-ones column. Thus they are orthogonal, with
\((m_0,\ldots,m_4)=(2,2,2,2,9)\). Define
\begin{equation}\label{eq:rho}
       \ra=\frac14\left(\id_9-\sum_{j=0}^4\frac{\rankone{z_j}}{m_j}\right).
\end{equation}

\begin{lemma}\label{lem:tiles}
The matrix \(\ra\) is a rational rank-four density operator, with
\(\ra z_j=0\) for all five letters. Both partial transposes fix it in the stated
bases. These invariances persist under all tensor powers grouped by party.
\end{lemma}
\begin{proof}
The parenthesis in \eqref{eq:rho} is an orthogonal projector of rank \(9-5=4\).
In the product basis, partial transposition on Bob sends the entry of \(R\) at
\(((i,j),(k,l))\) to the entry \(R_{(i,l),(k,j)}\). We write this map as
\(\pt_B\). Define \(\pt_A\) by swapping \(i,k\) instead. Each
\(\rankone{z_j}=\rankone{u_j}\tp\rankone{v_j}\) is a product of real symmetric
matrices, so it is fixed by both maps. The identity is fixed, too. With party
indices grouped, a matrix entry of a tensor power is a product of the
corresponding one-pair entries. The swap is coordinatewise.
\end{proof}

A state is PPT if its partial transpose is positive semidefinite. The fixed-point
property in Lemma~\ref{lem:tiles} implies PPT. It refers to these particular product
bases. The proof of the game will use the individual kernel equations
\(\ra z_j=0\). The entanglement of the resulting state will follow from the
score separation alone.

\subsection{A rational description with no square roots}
Arrange the components of a bipartite column by Alice row and Bob column.
For a matrix \(S_t\), write \(s_t=\sum_{i,j}(S_t)_{ij}\ket{i,j}\).
Use the four matrices
\begin{equation}\label{eq:S}
\begin{aligned}
 S_0&=\arr{1&1&1\\1&-8&1\\1&1&1},&
 S_1&=\arr{3&3&3\\-3&0&3\\-3&-3&-3},\\[3pt]
 S_2&=\arr{3&3&-3\\-3&0&-3\\-3&3&3},&
 S_3&=\arr{3&3&-3\\3&0&-3\\3&-3&-3}.
\end{aligned}
\end{equation}
Each matrix is constant on the four dominoes and has zero total. This puts
\(s_t\) in the orthogonal complement in \eqref{eq:rho}. The four domino
values of the last three matrices are three times the sign rows
\((++--),(+-+-),(+--+)\), in domino order \(0,1,2,3\).
They have vanishing sums and are mutually orthogonal. The first matrix
has value one on all the dominoes. These facts give orthogonality, and
\(8+8^2=8\cdot3^2=72\) gives the common squared norm. Hence
\begin{equation}\label{eq:ensemble}
  \ra=\frac{1}{288}\sum_{t=0}^3\rankone{s_t},\qquad
  u_j^\T S_t v_j=0\quad\text{for every }j,t.
\end{equation}
This derivation identifies precisely the integer arrays used in the rational
Lean proof. The formula can also be tested entrywise against \eqref{eq:rho}.

\begin{center}
\includegraphics[width=.98\linewidth]{geometry.pdf}
\end{center}
\captext{2}{The left array indexes coordinates on \emph{one} pair. Equal labels
mark the two coordinates of a domino. The star denotes the central coordinate.
On the right, each cell is a \emph{different pair}. Prescribing an Alice row and
a Bob column singles out a cell in which their product is a known kernel vector.}

\subsection{The four-copy meeting rule}\label{sec:meet}
Put \(K=\{0,1\}^2\), ordered \(00,01,10,11\). One block uses four pairs in
these slots. For a word \(w\in J^4\) write \(w_{st}\) for its letter at slot
\((s,t)\). Let Alice's two simple tensors \(x_0,x_1\) and Bob's two simple
tensors \(y_0,y_1\) obey the following prescriptions.
\[
 \begin{array}{ll}
   \text{In }x_s,&\text{the factor at each }(s,t)\text{ equals }u_{w_{st}}.\\
   \text{In }y_t,&\text{the factor at each }(s,t)\text{ equals }v_{w_{st}}.
 \end{array}
\]
Other factors are arbitrary. For fixed \(w\), use \(\mathcal U_w\) for the
set of all \(a x_0+b x_1\) obtained this way, and \(\mathcal V_w\) for the
analogous Bob set, with scalar coefficients. Rational coefficients and factors
suffice in the construction. The two simple tensors may vary from one element
to the next. We require no closure of these sets under addition.

\begin{lemma}[Meeting rule]\label{lem:meet}
For \(x\in\mathcal U_w,\ y\in\mathcal V_w\),
\(\ra^{\tp4}(x\tp y)=0\), in the grouped product basis. Equivalently every
four-copy amplitude of \eqref{eq:ensemble} vanishes at this product.
\end{lemma}
\begin{proof}
The product \(x_s\tp y_t\) contains \(u_{w_{st}}\tp v_{w_{st}}\) on
slot \((s,t)\) after the factors are put back in pair order. The tensor product
operator kills this vector there. All four terms therefore vanish after
expansion of \(x\tp y\). Alternatively the amplitude on simple tensors is a
product of four local amplitudes, one of which is zero by \eqref{eq:ensemble}.
A sum of nonnegative squared moduli is zero exactly when all the amplitudes
are zero.
\end{proof}

It suffices now to construct, for each question, a complete measurement such that
a reported position \((k,w)\) uses vectors in the prescribed set at block \(k\).
Alice and Bob need only their own question. No compatibility of their two trees
away from the reported position will be required.

\section{Dual bases on a question tree}\label{sec:dual}
All columns in this section are real. We use rational entries and rational positive
weights, while comparing symmetric matrices in the real positive semidefinite order.
A useful point is that a tree supplies a \emph{square} basis, even though consecutive
slots may use different bases on different branches.

\subsection{The local bound}
At any internal node choose the three columns \(f_i\) given by its increasing labels
from the list \(u\) on Alice or \(v\) on Bob. Index the chosen columns by \(i\in\idx3\).
The following table provides determinants in increasing order, together with
\(r^2\), the sum over the three unordered pairs of
\(\langle f_i,f_j\rangle^2/(\|f_i\|^2\|f_j\|^2)\).
\begin{center}
\setlength{\tabcolsep}{10pt}
\begin{tabular}{ccccc}
\toprule
Labels & \(\det U\) & \(\det V\) & \(r^2_U\) & \(r^2_V\)\\
\midrule
012 & \(-1\)& \(-1\)& \(1/2\)& \(3/4\)\\
013 & \(1\)& \(-1\)& \(3/4\)& \(1/2\)\\
014 & \(-1\)& \(-2\)& \(5/6\)& \(1/3\)\\
023 & \(-1\)& \(1\)& \(1/2\)& \(3/4\)\\
024 & \(-1\)& \(3\)& \(2/3\)& \(1/4\)\\
034 & \(2\)& \(1\)& \(1/3\)& \(5/6\)\\
123 & \(-1\)& \(-1\)& \(3/4\)& \(1/2\)\\
124 & \(-2\)& \(-1\)& \(1/3\)& \(5/6\)\\
134 & \(3\)& \(1\)& \(1/4\)& \(2/3\)\\
234 & \(-1\)& \(-2\)& \(5/6\)& \(1/3\)\\
\bottomrule
\end{tabular}
\end{center}
Here \(U,V\) are the three-column matrices for the indicated triple. Entries follow
by substituting \eqref{eq:u} in the determinant and dot products. For example,
\(014\) on Alice has squared overlaps \(1/2,1/3,0\), and the determinant of
\((e_0,e_0-e_1,e_0+e_1+e_2)\) is \(-1\).
An independent shortcut for the overlap bound is that the nonorthogonality graph
of \(u\) is the cycle \(0,1,3,2,4,0\) with squared edge weights
\(1/2,1/4,1/2,1/3,1/3\). The \(v\) list is a permutation. Any triple
has an orthogonal pair and at most two edges meeting at a vertex.

Thus any three local columns span on either side. This also checks
unextendibility directly. A product orthogonal to all five \(z_j\) would have
one of its two factors orthogonal to at least three of the corresponding local
columns. That factor would be zero.

Let \(d_i\) be the dual columns, \(f_i^\T d_j=\delta_{ij}\), and let
\(w_i=\|f_i\|^{-2}\). In particular, these data are rational. With
\(X=(f_0,f_1,f_2)\), the matrix of dual columns is \(X^{-\T}\).
Define \(\alpha=1+\sqrt{30}/6\).
\begin{lemma}\label{lem:local}
With \(F=\sum_i w_i\rankone{f_i}\) and \(G=\sum_i w_i^{-1}\rankone{d_i}\),
\[
    \sum_i f_i d_i^\T=\id,\qquad G=F^{-1},\qquad
    F\pre\alpha\id,\qquad G\pre6\alpha\id.
\]
Exchanging \(f_i,d_i\) and replacing \(w_i\) by its reciprocal preserves the
cross identity and interchanges the two bounds.
\end{lemma}
\begin{proof}
The identities follow by matrix multiplication with
\(F=X\operatorname{diag}(w_i)X^\T\).
If \(B\) has the unit columns \(f_i/\|f_i\|\), then \(F=BB^\T\) is similar to
\(B^\T B\). The latter Gram matrix has diagonal one. At least one off-diagonal
pair vanishes, so expansion of its characteristic polynomial gives
\((\lambda-1)((\lambda-1)^2-r^2)\).
As \(r^2\le5/6\), the eigenvalues are in
\([1-\sqrt{30}/6,\,1+\sqrt{30}/6]\). Inverting the lower endpoint gives
\(6+\sqrt{30}=6\alpha\). The exchanged cross identity is the transpose of the first.
\end{proof}

\subsection{A basis that can change with the prefix}
At slot \((s,t)\), start with the columns \((f_i,d_i,w_i)\) of the current
node. For Alice put \(b=s\) and use the \(u\) list. For Bob put \(b=t\)
and use the \(v\) list. The ordered local data are
\begin{equation}\label{eq:swap}
 (x_i,y_i,\lambda_i)=
 \begin{cases}
    (f_i,d_i,w_i)& b=0,\\
    (d_i,f_i,w_i^{-1})& b=1.
 \end{cases}
\end{equation}
Here \(x_i,y_i\) are the two columns on the \emph{same} player's side.
The local weighted frame sums for them are bounded, respectively, by
\((\alpha,6\alpha)\) times the identity if \(b=0\), with the bounds
interchanged if \(b=1\).

On a path \(\ell\) tensor the successive \(x_i\)'s into \(X_\ell\) and
the \(y_i\)'s into \(Y_\ell\). Multiply the four \(\lambda_i\)'s to obtain
\(\lambda_\ell\). The factor at a given depth uses the node reached by the
previous letters. This construction yields 81 column pairs in dimension 81.
For a leaf word \(w\), every linear combination of \(X_\ell,Y_\ell\)
belongs to \(\mathcal U_w\) for Alice, or \(\mathcal V_w\) for Bob.
In fact \(X_\ell\) has the prescribed factors in row zero and \(Y_\ell\)
in row one for Alice. Bob has the corresponding two columns.

\begin{lemma}[Adaptive tensoring]\label{lem:tensor}
For either side and any allowed tree,
\begin{align}
 \sum_\ell X_\ell Y_\ell^\T&=\id,\label{eq:cross}\\
 F_*=\sum_\ell\lambda_\ell\rankone{X_\ell}&\pre M\id,\qquad
 G_*=\sum_\ell\lambda_\ell^{-1}\rankone{Y_\ell}\pre M\id,\label{eq:bounds}\\
 F_*G_*&=G_*F_*=\id,\qquad M=36\alpha^4=241+44\sqrt{30}.\label{eq:inverse}
\end{align}
\end{lemma}
\begin{proof}
Use induction from the leaves toward the root. For the empty path the three
sums are the scalar 1. Suppose that after choosing child \(i\), the rest of
the tree has cross sum \(\id'\) and first weighted frame sum \(F'_i\pre c\id'\).
Write \(F=\sum_i\lambda_i\rankone{x_i}\pre a\id\) for the parent.
The combined cross sum is
\(\sum_i(x_i y_i^\T)\tp\id'=\id\tp\id'\) by Lemma~\ref{lem:local}.
The residual for the proposed first frame bound has the decomposition
\begin{align*}
 ac\,\id\tp\id'-\sum_i\lambda_i\rankone{x_i}\tp F'_i
   &=(a\id-F)\tp(c\id')\\
   &\quad+\sum_i\lambda_i\rankone{x_i}\tp(c\id'-F'_i).
\end{align*}
Each term is positive. The same computation with \(y_i,\lambda_i^{-1}\)
gives the second frame bound. Only the bounds for the subtrees must agree.
The subtrees themselves can differ. Each side uses exactly two slots of each
orientation, giving the common bound \(\alpha^2(6\alpha)^2=M\).

Finally let \(X,Y\) have the full columns \(X_\ell,Y_\ell\), and put
\(W=\operatorname{diag}(\lambda_\ell)\). Equation~\eqref{eq:cross} says
\(XY^\T=\id\). Since both matrices are square, \(Y^\T=X^{-1}\),
so \(XWX^\T\) and \(YW^{-1}Y^\T\) are inverses. Expanding \(36\alpha^4\)
gives the stated value of \(M\).
\end{proof}

\subsection{Polarization and the number 121}
The reciprocal relation saves a factor in the next estimate. Adding the two
individual bounds in \eqref{eq:bounds} would obscure this saving.
\begin{lemma}\label{lem:split}
Define, for each selected block and each of its leaves,
\[
  P_\ell^\pm=\frac{\lambda_\ell}{4}
     \rankone{X_\ell\pm\lambda_\ell^{-1}Y_\ell},
  \qquad P=\sum_\ell P_\ell^+,\qquad B=\sum_\ell P_\ell^- .
\]
Then \(P-B=\id\) and \(P\pre121\id\). In particular the rational matrices
\begin{equation}\label{eq:split}
 A_\ell=P_\ell^+/121,\qquad C_\ell=P_\ell^-/120,\qquad
 D=(121\id-P)/120
\end{equation}
are positive semidefinite and satisfy, for \(A=\sum_\ell A_\ell\),
\(C=\sum_\ell C_\ell\),
\begin{equation}\label{eq:relations}
       C+D=\id,\qquad A=C+D/121 .
\end{equation}
\end{lemma}
\begin{proof}
Expand the two squares and use the cross sum and its transpose. This gives
\(4P=F_*+G_*+2\id\) and \(4B=F_*+G_*-2\id\). By
\eqref{eq:inverse}, \(F_*,G_*\) commute. Their positive residuals commute as
well, so their product is positive by simultaneous orthogonal diagonalization.
The identity \((241+44\sqrt{30})(241-44\sqrt{30})=1\) now gives
\[
  0\pre(M\id-F_*)(M\id-G_*)
     =(M^2+1)\id-M(F_*+G_*)
     = M\bigl(482\id-F_*-G_*\bigr).
\]
Consequently \(P\pre(482+2)\id/4=121\id\).
The definitions imply \eqref{eq:relations} by substituting \(B=P-\id\).
All square roots entered only in the estimates. The effects in
\eqref{eq:split} use rational columns and weights.
\end{proof}

The factor \(121\) dictates how many blocks to include in a question.
Requiring \(121\) blocks on one side of a binary coloring then leads to the
choice \(2\cdot121-1=241\) available blocks. The order of these choices is
important. The estimate is proved uniformly over all trees, including trees
that depend on every prefix.

\section{Complete local measurements and perfect play}\label{sec:strategy}
\subsection{An explicit effect for every answer}
Fix a question. Work in the order of its 121 chosen blocks, placing identities
on all 120 unchosen ones. Use the construction of Section~\ref{sec:dual}
on each chosen block, with the appropriate player's convention.
Let \(D_{<i}=\bigotimes_{j<i}D_j\) and \(D_{>i}=\bigotimes_{j>i}D_j\),
where \(i,j\) are ranks among the chosen blocks. Use scalar one for empty
tensor products, and let \(\id_{>i}\) denote the corresponding identity.
For answer \((i,\ell)\) define the reported effect
\begin{equation}\label{eq:strategy}
 \boxed{\,
  D_{<i}\tp
    \left(A_{i,\ell}\tp D_{>i}
       + C_{i,\ell}\tp(\id_{>i}-D_{>i})\right).
 \,}
\end{equation}
Reinsert the unused factors and permute to the common block order.
Denote the result by \(E_{q,a}\) for Alice and \(H_{r,b}\) for Bob.
The subscript \(\ell\) refers to the path of four answer ranks on the
chosen tree. Thus the formula is local to the input and answer of one party.

\begin{proposition}[Completeness]\label{prop:povm}
Formula~\eqref{eq:strategy} gives rational positive semidefinite matrices
summing to the identity on each question. They can be refined into a finite
sum of weighted rank-at-most-one effects, each a product over four-pair blocks.
\end{proposition}
\begin{proof}
By \eqref{eq:relations}, \(0\pre D_j\pre\id\), so the same holds on
every product of these factors. For instance expand
\(\bigotimes_{j>i}(C_j+D_j)\) and remove the all-\(D\) term to obtain a
positive expansion of \(\id_{>i}-D_{>i}\). This proves positivity of
\eqref{eq:strategy} even when the tail is empty. Rationality is immediate.

Summing over \(\ell\) at fixed \(i\) and substituting
\(A_i=C_i+D_i/121\) gives
\[
     D_{<i}\tp C_i\tp\id_{>i}
       +\frac1{121}\bigotimes_j D_j .
\]
The first terms sum to \(\id-\bigotimes_jD_j\), by partitioning the
terms of \(\bigotimes_j(C_j+D_j)\) according to the first occurrence of
\(C\). The other 121 terms supply exactly \(\bigotimes_j D_j\).

Each factor in the expansion can be split into finitely many positive
rank-at-most-one terms. To keep rational entries and weights, let \(T\)
be a rational symmetric positive semidefinite matrix. If a diagonal entry
\(T_{ii}\) vanishes, positivity on \(e_i+t e_j\) for both signs of small
real \(t\) implies \(T_{ij}=0\) for every \(j\). Otherwise, at a positive
pivot \(p=T_{ii}\), put \(v=T e_i\). Then
\[
  T=\frac1p\rankone v+T',\qquad
  x^\T T'x=
   \left(x-\frac{v^\T x}{p}e_i\right)^{\!\T} T
   \left(x-\frac{v^\T x}{p}e_i\right)\ge0 .
\]
The residual \(T'\) has row and column \(i\) zero. Recursing on the
remaining coordinates proves the claim, including the zero matrix.
When expanding each reported effect leave the distinguished
\(A_{i,\ell}\) or \(C_{i,\ell}\) as given in \eqref{eq:split}.
\end{proof}

\subsection{Eliminating the losing events}
\begin{proposition}\label{prop:perfect}
With resource \(\res=\ra^{\tp964}\), the measurements
\eqref{eq:strategy} win \eqref{eq:win} with certainty for each input pair.
\end{proposition}
\begin{proof}
If \(z(q,a)=z(r,b)=(k,w)\), both reported effects have a distinguished
factor at the same physical block \(k\), even if its two ranks differ.
In the positive expansion of Alice's effect, that factor is a nonnegative
multiple of \(\rankone x\) with \(x\in\mathcal U_w\).
For Bob it is a multiple of \(\rankone y\) with
\(y\in\mathcal V_w\). This holds for both signs in the polarization.
Each pair of summands therefore has a zero factor in its Born trace at
\(k\), by Lemma~\ref{lem:meet}. Indeed the trace of the tensor product is
the product of the traces after regrouping by block. Summing gives
\[
         z(q,a)=z(r,b)\ \Longrightarrow\
           \tr\bigl((E_{q,a}\tp H_{r,b})\res\bigr)=0 .
\]
The converse is unnecessary. The normalized distribution of
\eqref{eq:born} now gives score one conditionally on \((q,r)\).
There is no step that discards an outcome.
\end{proof}

\guide{How to evaluate one event.}Expanding just the two parentheses in
\eqref{eq:strategy} gives a sum of three signed tensor products for each
reported effect. There are at most nine products of block traces to evaluate.
The negative coefficient appears only in this arithmetic expansion.
For a block effect pair \(U,V\), the local trace can be computed by contracting
four copies of the matrix with entries
\[
    T_{(i,k),(j,l)}
      =\frac1{288}\sum_t (S_t)_{ij}(S_t)_{kl}
\]
against \(U_{ki}\) and \(V_{lj}\) with multi-indices in the four slots.
The effects \(U,V\) are rational symmetric. The rearrangement \(T\) is
rational but need not be symmetric. For instance
\(288 T_{(0,0),(0,1)}=28\) whereas \(288 T_{(0,1),(0,0)}=-8\).
The accompanying evaluator uses this contraction. The referee
\eqref{eq:win} performs no matrix computation.

\section{Entanglement and the obstruction to distillation}\label{sec:bound}
\subsection{Separation from all separable states}
Call a state separable when it belongs to the closed real convex hull of
\(\{X\tp Y:X,Y\suc0,\ \tr X=\tr Y=1\}\). In finite dimension this agrees with
the finite-mixture definition. Indeed in a real vector space of dimension \(m\)
any convex combination with more than \(m+1\) terms can be shortened. An
affine dependence of the points gives a nonzero perturbation of their weights
with zero sum and zero weighted vector. Move until the first weight vanishes.
The product states form a compact set, so the image of \(m+1\) such points and
the compact coefficient simplex is compact. The closed-hull formulation
also allows a direct separation argument.

\begin{lemma}\label{lem:ent}
Any state attaining a score strictly above the classical bound with fixed local
POVMs is entangled.
\end{lemma}
\begin{proof}
On a product state \(X\tp Y\) the trace in \eqref{eq:born} factors into
\(\tr(E_{q,a} X)\tr(H_{r,b}Y)\). These factors are normalized local distributions.
The score therefore obeys the classical bound. Replacing the trace by its real
part extends the score to a continuous real-linear functional on all matrices.
The same inequality holds on the closed convex hull, since the corresponding
half-space is closed and convex.
\end{proof}
In particular \(\res\) is entangled by Propositions~\ref{prop:classical}
and~\ref{prop:perfect}. This reasoning includes local states and measurements
with complex entries, regardless of the real structure used to find the example.

\subsection{A quantitative obstruction for all powers}
Let \(R\) be any PPT state on finite-dimensional spaces. For arbitrary
nonnegative integers \(m,k\), consider the two-qubit outputs
\begin{equation}\label{eq:kraus}
     T=\sum_{j=1}^k(A_j\tp B_j)R^{\tp m}(A_j\tp B_j)^* .
\end{equation}
Each local matrix is a complex linear map from its \(m\)-copy input space to
\(\C^2\). We impose no contraction or trace constraint. Denote the set of
all such outputs, as all the parameters vary, by \(\mathcal F(R)\).
Let \(S_-=\rankone{\psi^-}\) for
\(\psi^-=(\ket{01}-\ket{10})/\sqrt 2\), and \(v=\ket{00}+\ket{11}\).

\begin{proposition}\label{prop:ppt}
For every \(T\in\overline{\mathcal F(R)}\),
\[
      \tr(S_- T)\le \tfrac12\tr T .
\]
Thus \(S_-\notin\overline{\mathcal F(R)}\).
Each positive-trace branch has normalized singlet overlap at most \(1/2\).
\end{proposition}
\begin{proof}
For rectangular \(A,B\), entrywise conjugation denoted by a bar, and any
matrix \(X\) on the input product, one has
\begin{equation}\label{eq:pt}
 \pt_B\bigl((A\tp B)X(A\tp B)^*\bigr)
    =(A\tp\overline B)\pt_B(X)(A\tp\overline B)^*.
\end{equation}
It suffices to take \(X=U\tp W\), since products of matrix units span.
The identity is then \((BWB^*)^\T=\overline B W^\T B^\T\) on Bob's factor.
In particular \(\pt_B(R^{\tp m})=(\pt_B R)^{\tp m}\suc0\), and
\(\pt_B(T)\suc0\) by summing the positive congruences. The same is true of
\(T\) itself. Partial transposition is self-adjoint for the trace pairing,
as one sees by relabeling the two Bob indices. Direct expansion gives
\(\pt_B(\rankone v)=\id-2S_-\). Hence
\[
  0\le\tr(\rankone v\,\pt_B(T))=\tr T-2\tr(S_- T).
\]
This linear inequality persists under all limits in the fixed output matrix
space, including sequences with varying input power and number of terms.
Since \(S_-^2=S_-\) and \(\tr S_-=1\), it violates the inequality.
\end{proof}

For each \(m\) the trace-one input has some strictly positive diagonal entry
in a product basis. Taking the two local row selectors for that entry and
sending their respective basis vectors to \(\ket0\) gives a positive-trace
branch. Normalizing a success branch is also covered by \eqref{eq:kraus}.
Scale all \(A_j\) by \((\tr T)^{-1/2}\). This works even for a sequence of
success probabilities tending to zero, with the scaling performed separately
on each member.

\subsection{Operational meaning}
Distillation by local operations and classical communication (LOCC) would allow
singlet extraction with fidelity tending to one from finitely many input copies
per trial. We use overlap with the pure target, the squared-fidelity convention.
A protocol producing many accurate singlets would yield a single accurate one
by discarding the others. For example, the projector testing the first singlet
tensored with identity dominates the projector testing all of them.

In a finite protocol refine each local instrument outcome into its Kraus labels.
Along a fixed transcript, the product of all Alice maps and the product of all
Bob maps act on separate factors. Choices of later maps can depend on earlier
messages because the transcript has been fixed. Summing accepted transcripts
gives \eqref{eq:kraus}. Pure local ancillas can be incorporated into the local
input maps. Mixtures can be refined into branches, and discarding a local
register is a sum over its basis bras. Thus no finite protocol or limit of
such output states can approach the singlet. For the general operational
convention we also invoke the established theorem that a distillable bipartite
state must have a partial transpose with a negative
eigenvalue \cite{HHH}. The inclusion of LOCC in separable operations is
discussed in \cite{LOCC}. Lean treats the matrix family and its closure
directly. The identification with protocols is made here.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The counts and the classical bound were established in Section~\ref{sec:game}.
The state uses \(4\cdot241=964\) pairs, so its local dimension is \(3^{964}\).
Lemma~\ref{lem:tiles} gives invariance and positivity. The complete measurements
of Proposition~\ref{prop:povm} give probability one of winning by
Proposition~\ref{prop:perfect}. A binary payoff is bounded by one.
Lemma~\ref{lem:ent} and Proposition~\ref{prop:ppt}, with the operational
argument above, give bound entanglement.
\end{proof}

\subsection{What perfect play can certify here}
The observed correlation has zero local fraction. Indeed, if it were a convex
mixture with positive local weight, the mixture would lose with positive
probability even if the remaining component won with certainty. This is one
form of the equivalence studied in \cite{Liu}.

Conversely the game does not force bound entanglement as a property of every
realization. With fixed measurements and a perfect mixed state, every positive
eigenvalue component of that state wins perfectly, since each losing
probability is a nonnegative sum. More strongly, for a positive losing effect
\(Z\), the equation \(\tr(ZR)=0\) implies \(Z^{1/2}R^{1/2}=0\) by the
squared Hilbert--Schmidt norm. Thus every unit vector in the support also wins.
None can be a product by Lemma~\ref{lem:ent}. This observation explains why
the use of a PPT resource is an attainment statement and why no self-testing
conclusion follows.

\section{A distinct support game and its rational certificate}\label{sec:support}
The proof in \Lcode{BoundGame.lean} uses a different game.
It quantifies over weighted rational frames and uses the support of the resulting
probability table as its payoff. We reconstruct the argument both to identify
what that proof establishes and to give a second construction of a game.
Throughout this section we keep the support game separate from \eqref{eq:win}.

\subsection{From arrays to complex operators}\label{sec:arrays}
For finite sets \(I,T\) let \(S=(S_{tij})\) be a rational array on
\(T\times I\times I\). Set \(s_t=\sum_{i,j}S_{tij}\ket{i,j}\) and write
\(L\) for the complex matrix with these columns. Put
\[
      Z=\sum_{t,i,j} S_{tij}^{\,2},\qquad \rho(S)=LL^*/Z .
\]
The property \Lcode{Alive} is existence of at least one nonzero entry.
It is equivalent to \(Z>0\) and forces both index sets to be inhabited.
Only for such arrays do we interpret the quotient as a density. Indeed
\(\tr(LL^*)=Z\) and \(LL^*\suc0\). The checked condition \Lcode{PT} is
\[
      \sum_t S_{tij}S_{tkl}=\sum_t S_{til}S_{tkj}
                       \quad(i,j,k,l\in I).
\]
These are exactly the entries of the numerator compared with their
Bob-transposed entries. Dividing by \(Z>0\) gives an equivalence with
\(\pt_B(\rho(S))=\rho(S)\). The matrix is real symmetric, so transposing
the whole matrix gives the corresponding Alice equality.

A frame has a finite label set and columns \(x_a\in\Q^I\) of weights
\(w_a\in\Q_{\ge0}\). Its completeness equation is
\(\sum_a w_a x_{ai}x_{aj}=\delta_{ij}\).
As complex matrices the effects \(w_a\rankone{x_a}\) are positive and
sum to the identity. In nonzero dimension the equation at \(i=j\)
rules out the empty frame and the all-zero measurement.
For a Bob frame \((h_b,y_b)\), the trace calculation is
\begin{align}
 \tr\bigl((w_a\rankone{x_a}\tp h_b\rankone{y_b})\rho(S)\bigr)
    &=\frac{1}{Z}\sum_t
       s_t^*(w_a\rankone{x_a}\tp h_b\rankone{y_b})s_t \notag\\
    &=\frac{w_a h_b}{Z}\sum_t
       \left(\sum_{i,j}x_{ai}y_{bj}S_{tij}\right)^2 .\label{eq:prob}
\end{align}
The first equality cycles \(L^*\) under the trace. The second uses reality of
the columns and arrays. This is a full complex trace equality with a rational
right side. Summing each frame once gives one. Equivalently, the weighted
Parseval identity \(\sum_a w_a(x_a^\T v)^2=v^\T v\) follows by expanding
completeness, and applying it twice recovers \(Z/Z\).
The probability vanishes precisely when \(w_a=0\), \(h_b=0\), or all the
displayed inner amplitudes vanish. The last condition alone is
\Lcode{blocked}. It suffices for rejection for every choice of the weights.

The tensor array on positions \(k\in K'\) is defined entrywise by
\(\prod_{k\in K'} S_{t(k),i(k),j(k)}\).
Summing its squared entries separates into \(Z^{|K'|}\), by distributivity
over all three function spaces. The normalized Gram entries consequently
multiply as well. For \(S\) from \eqref{eq:S}, the formal object
\Lcode{tilesPower} \(n\) groups \(n\) blocks of four copies. Its local basis
is indexed by functions \(\idx n\to(K\to\idx3)\). In particular \(n=241\)
has exactly the resource of Theorem~\ref{thm:main}. At \(n=0\) the function
space is a singleton. Every trace-one state there is a product state, which
excludes a gap by Lemma~\ref{lem:ent}.

\newpage
\subsection{The coloring condition}\label{sec:signed}
For a set \(\mathcal E\) of rational columns let
\[
 \mathcal C(\mathcal E)=
    \left\{\sum_{j=1}^r c_j\rankone{v_j}:r\ge0,\ c_j\in\Q_{\ge0},
                              \ v_j\in\mathcal E\right\}.
\]
The empty sum is permitted. Membership of \(\id\) provides a complete
frame on the required columns. The signed span is the difference
\(\mathcal C(\mathcal E)-\mathcal C(\mathcal E)\), a rational vector
space by separating positive and negative coefficients.

Color the \(5^4\) words of one block red or blue. Set
\(\mathcal E_A=\bigcup_{w\ {\rm red}}\mathcal U_w\) and
\(\mathcal E_B=\bigcup_{w\ {\rm blue}}\mathcal V_w\), using rational
choices only. On at least one side the signed span contains the identity.
Here is a proof that does not estimate any condition number.

Choose a monochromatic ternary subtree by the five-child majority argument.
Use the side of its color. For simplicity call the two simple tensors of that
side \(x,y\), subject to the appropriate row or column constraints for a word.
The symmetric cross term
\[
     xy^\T+yx^\T=\tfrac12\bigl(\rankone{x+y}-\rankone{x-y}\bigr)
\]
is in the signed span at each leaf. We claim that at any node it remains in
the signed span when only the prescriptions in the node's prefix are imposed.
At a parent, keep all factors fixed except the one prescribed by the next
letter. Exactly one of \(x,y\) has such a prescribed factor in that slot.
The cross term depends linearly on that one factor. The three child values
span \(\Q^3\) by the determinant table. Expand an arbitrary replacement in
them and apply the child claims linearly. Induction up to the root frees all
slots. Taking \(x=y\) to be a product basis column and summing half the
cross terms now gives the identity. In the Lean induction one can free any
chosen set of slots, with the same multilinear argument.

\subsection{From a signed identity to a complete frame}\label{sec:cover}
Suppose \(X-Y=\id\), with \(X,Y\in\mathcal C(\mathcal E)\).
Take a nonnegative rational \(d_0\) for which \(d_0\id-Y\) has an
unrestricted rational positive expansion. One choice is the sum of the
weighted squared column norms in \(Y\), because
\[
   \|v\|^2\id-\rankone v
    =\tfrac12\sum_{a,b}\rankone{v_a e_b-v_b e_a}
\]
by expansion. The choices
\[
 C=Y/(d_0+1),\qquad D=\id-C,\qquad p=1/(d_0+2)
\]
give \(D\suc0\) with an unrestricted rational expansion,
\(C\in\mathcal C(\mathcal E)\), and
\(C+pD=X/(d_0+2)\in\mathcal C(\mathcal E)\).
For a side with no such identity take \(C=0,D=\id,p=0\). This zero
choice alone makes no assertion of a complete measurement on assigned rays.

\newpage
\begin{lemma}[Covering identity]\label{lem:cover}
Suppose in block \(i\) one has \(C_i+D_i=\id\), \(p_i\ge0\), and
both \(C_i\) and \(C_i+p_iD_i\) in a prescribed cone
\(\mathcal C(\mathcal E_i)\). Assume \(D_i\) has an unrestricted rational
positive expansion and all data are rational. If \(\sum_i p_i\ge1\),
there is a complete product frame in which every column has some factor in
the corresponding \(\mathcal E_i\).
\end{lemma}
\begin{proof}
Let \(c_i=p_i/\sum_j p_j\). Expand the identity as
\(\bigotimes_i(C_i+D_i)\). Partition by the set of \(C\) factors.
Assign fraction \(c_i\) of the empty-set term to the singleton \(i\).
The result for that singleton is
\[
 (C_i+c_iD_i)\tp\bigotimes_{j\ne i}D_j
\]
in the original order. The first factor is in the prescribed cone by convexity
between \(C_i\) and \(C_i+p_iD_i\), with common interpolation parameter
\(1/\sum_jp_j\). Each untouched term has at least two prescribed factors.
Expand all factors into positive rational sums. Zero matrix terms may be
omitted. This proves the assertion, including the threshold case of equality.
\end{proof}
When exactly 121 blocks have gain \(1/121\), this expansion specializes to
the one used in Proposition~\ref{prop:povm}. Reporting the first chosen
factor of each nonempty subset recovers \eqref{eq:strategy}.

\subsection{Fixing the menu and testing all tables}\label{sec:menu}
Take one split on each side for each block coloring as above. There are
finitely many colorings and the sum of the two gains is positive for each,
so its minimum \(\varepsilon\) is positive. Choose an integer \(n>2/\varepsilon\).
For every coloring of all \(n\) blocks the total gain across the two sides
exceeds two. One side reaches one and has the complete frame of
Lemma~\ref{lem:cover}. Give the other side any fixed complete frame.
Choose and freeze these two frames for \emph{every} coloring. They determine
a menu with the same question alphabet on both sides. The question to
one player selects just that player's local frame.

For each pair of frames let the payoff be the indicator of nonzero
\eqref{eq:prob}. This is the usual support game. Normalization immediately
gives perfect play for those frames. The essential step is to rule out a pair
of deterministic tables supported everywhere. Given tables, color \((k,w)\)
red if no selected Alice column on any question has a product representation
with factor in \(\mathcal U_w\) at \(k\). Color it blue otherwise. The
condition is existential on the blue side, so nonuniqueness of product
representations causes no problem. Apply the menu property to this coloring.
If Alice has the prescribed frame, her selected column supplies exactly the
red occurrence declared absent. Otherwise Bob's selected column meets a blue
word. By definition there is an Alice question with the matching factor.
Lemma~\ref{lem:meet} makes this question pair lose. This proves the
deterministic bound, including responses that choose zero-weight labels.

If frame labels depend on the question, use their disjoint union over all
questions as a fixed alphabet on each side. At question \(q\), give zero
weight to labels bearing another tag. A wrong tag loses automatically.
If all tags match, the dependent-table argument applies. Each alphabet is
nonempty by completeness. This also explains why the support game cannot
be made vacuous by empty label sets.

\newpage
\begin{corollary}[Quantitative support game]\label{cor:support}
On the same 964-pair state there is also a game with \(2^{150625}\)
questions per player, rational effects of rank at most one, perfect play,
and uniform classical loss at least \(2^{-301250}\).
\end{corollary}
\begin{proof}
For each block coloring retain a monochromatic ternary tree. Apply
Lemma~\ref{lem:split} on the side of that color and use gain \(1/121\).
Among 241 blocks at least 121 have the same side. Thus Lemma~\ref{lem:cover}
applies without taking a minimum. The preceding menu and padding construction
works with all \(2^{241\cdot625}\) colorings as questions. The quantitative
Lean proof uses the equivalent convention of marking a position red when Bob
ever selects a matching factor. A forced red Alice selection then meets such
a Bob answer, while a forced blue Bob selection contradicts the mark.
Proposition~\ref{prop:classical}'s averaging argument gives the stated loss.
\end{proof}
This corollary has a different question count and a finer measurement
description than Theorem~\ref{thm:main}. A winning event of the selection
game need not be in the support of its displayed quantum strategy.

\section{Which other resources does the argument cover?}\label{sec:general}
The kernel criterion and the majority construction extend to other
states. Square local bases give a smaller copy bound. The results
of this section are proved on paper.

\subsection{A finite family of product zeros}
Let \(R\) be any state on \(\C^{d_A}\tp\C^{d_B}\), in positive finite
dimensions. Call a finite family of nonzero kernel products
\(u_j\tp v_j\), \(j\in J\), \emph{unextendible} if there is no nonzero
product perpendicular to the entire family. The family need not be
orthogonal. Equivalently, in every red--blue coloring of \(J\), either
the red \(u_j\)'s span Alice's space or the blue \(v_j\)'s span Bob's.
If neither spans, a nonzero vector orthogonal to each local span gives
the prohibited product. In the opposite direction a prohibited product
lets us color each index by a side where the inner product vanishes.
This is the spanning test used for product bases in \cite{Tiles}.

For each side permit a collection of index subsets giving bases of that
side's space, sufficient that every coloring contains a red Alice basis
or a blue Bob basis. Taking all such bases always works. Normalize
the local columns in each basis and let \(\kappa\) be an upper bound
on the ratios of largest to smallest eigenvalue of their frame operators.
The number of bases is finite, so one can take \(1\le\kappa<\infty\).
Positive rescaling before calculating the frame operators is also
permitted if fixed separately for each basis.

\begin{theorem}[Square-basis bound]\label{thm:general}
Under these hypotheses put
\[
 L=\left\lceil\frac{(\kappa+\kappa^{-1})^2}{4}\right\rceil,
 \qquad n=2L-1 .
\]
There is a finite bipartite selection game with no perfect classical
strategy and a perfect strategy on \(R^{\tp 4n}\). Side \(i\) with \(b_i\) allowed bases has \(Ld_i^4\) answers and
\(\binom nL b_i^{L(1+d_i+d_i^2+d_i^3)}\) questions.
\end{theorem}
\begin{proof}
Fix an ordering of \(J\). Use the board \(\idx n\times J^4\).
A party chooses \(L\) blocks, then on each selected block chooses at
every internal node a permitted basis of its own side in increasing index
order. Both parties report one position by ranks. Counting nodes gives
the asserted counts, with \(b_i>0\) by the constant colorings. The rule
still rejects equality of the two positions.

Color the full word sets by Bob's table image as in
Proposition~\ref{prop:classical}. At each parent color it red if its
red children contain an Alice basis. Otherwise give it blue, since its
blue children contain a Bob basis. Retain the corresponding children.
If \(L\) roots are blue there is an all-blue Bob question, impossible
by his table. Otherwise \(L\) roots are red and Alice must select a
point attained by Bob. This handles different question families. The
uniform loss bound is the reciprocal of the product of their sizes,
by the same averaging proof.

For a chosen local basis let \(X\) have its columns \(f_i\) and let
\(d_i'\) be the dual columns of \((X^{-1})^*\). Write \(l,h\) for
the extreme eigenvalues of \(XX^*\), and use the same weight
\(\lambda=(lh)^{-1/2}\) on all its columns. The cross sum is
\(X X^{-1}=\id\). The paired frame operators
\[
             \lambda XX^*,\qquad \lambda^{-1}(XX^*)^{-1}
\]
are mutual inverses, both bounded by \(\sqrt{h/l}\,\id\).
Apply \eqref{eq:swap} with \(d_i'\) and this weight, replacing transposes
by adjoints throughout Lemma~\ref{lem:tensor}. Its induction uses only
cross sums, positive tensor products and scalar bounds. There are
\(d_i^4\) leaves in dimension \(d_i^4\) on side \(i\), so again the
full weighted frame operators are inverses. The common upper bound
is \(M=\kappa^2\). The residual product in Lemma~\ref{lem:split} now
gives
\[
         F_*+G_*\pre (M+M^{-1})\id,\qquad
         P\pre\frac{M+M^{-1}+2}{4}\id\pre L\id .
\]
As before \(P-B=\id\). For \(L>1\) use \eqref{eq:split}
and \eqref{eq:strategy} with \(121,120\) replaced by \(L,L-1\).
For \(L=1\) we already have \(P=\id\), so use just the positive-sign
effects. In either case the distinguished local factor is a combination
of the two prescribed rows or columns, allowing scalar multiples on
the prescribed lines. At a collision each pair of simple terms has
a factor proportional to one of the given kernel products. Thus
Lemma~\ref{lem:meet} and the trace calculation of
Proposition~\ref{prop:perfect} apply verbatim over \(\C\).
\end{proof}

\begin{corollary}[An existential criterion for tensor powers]\label{cor:powers}
Some finite positive power of \(R\) admits a perfect strategy in a finite
game with a strict classical gap if and only if, for some finite positive
integer \(k\), the kernel products of \(R^{\tp k}\) have no common nonzero
orthogonal product.
\end{corollary}
\begin{proof}
For sufficiency choose a finite basis of the span of all those products
from among them. It has the same orthogonal complement. Apply
Theorem~\ref{thm:general} to the \(k\)-copy state.

Conversely suppose a power admits such a game. If \(x\tp y\ne0\) were
orthogonal to all its kernel products, spectrally refine each local POVM
into positive multiples of rank-one effects. For each question, select
one refined ray having nonzero overlap with the corresponding factor
\(x\) or \(y\). Completeness guarantees existence. Every pair of selected
rays has product with nonzero overlap with \(x\tp y\) and hence lies
outside the kernel. Its probability is positive by positivity of the state.
The original answers containing those rays also have positive probability,
so they win on every tested input pair. This yields a perfect deterministic
table pair, a contradiction.
\end{proof}

This criterion has existential quantifiers on both sides. In the sufficient
direction the power used in the game can exceed \(k\). It gives no procedure
for deciding the unbounded search over \(k\). The spanning condition concerns kernel products. Absence of a product
in the support would test orthogonality against the \emph{whole} kernel.
These tests coincide if product vectors span the kernel, as they do for
the five orthogonal Tiles products on one pair.

\newpage
\subsection{Rank-four PPT states of two qutrits}
Chen and Djokovi\'c \cite[Theorem~22]{Chen} prove that the kernel
of every entangled rank-four PPT state of two qutrits contains six
product rays in general position. In particular, any three of their
local factors on either side are independent. Pick five of the six
and take all triples. The spanning test holds by majority, giving the
following consequence of that external theorem.

\begin{corollary}\label{cor:rank}
Every entangled rank-four PPT state of two qutrits has a finite power
that wins a finite bipartite game perfectly with a strict classical gap.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:general} to the five rays above. Tensor powers
preserve PPT, so Proposition~\ref{prop:ppt} applies.
\end{proof}
Here the number of copies can depend on the actual local bases. No
invariance under partial transposition is asserted for an arbitrary
state in this class. No local filter needs to succeed during the game.

\subsection{Pyramid and the scope of copy counts}\label{sec:pyramid}
In the original Pyramid construction of Bennett et al.\ \cite{Tiles},
put \(\theta=2\pi/5,\ h=\sqrt{-\cos(2\theta)}\) and use the unit columns
\[
 u_j=(\cos(j\theta),\sin(j\theta),h)^\T/\sqrt{1+h^2},
 \qquad v_j=u_{2j\bmod5}.
\]
The one-step inner product is
\(g=(\cos\theta-\cos(2\theta))/(1-\cos(2\theta))=(\sqrt5-1)/2\),
using \(2\cos\theta=(\sqrt5-1)/2\). The latter follows by dividing
\(1+z+z^2+z^3+z^4=0\) at \(z=e^{i\theta}\) by \(z^2\) and taking the
positive root for \(z+z^{-1}\). The two-step inner product is zero.
Distinct indices are two steps apart at one of the two sites. Thus the
five products are orthonormal and the analogue of \eqref{eq:rho}
is a PPT-invariant density matrix on their orthogonal complement.

Each triple induces one or two edges in the pentagon. Its unit Gram
matrix has eigenvalues \(1,1\pm r\) with \(r=g\) or \(\sqrt2 g\),
as in Lemma~\ref{lem:local}. All triples therefore span. At worst
\(r^2=3-\sqrt5\) and \(\kappa=(1+r)/(1-r)\). Consequently
\[
   \frac{(\kappa+\kappa^{-1})^2}{4}
      =\left(\frac{1+r^2}{1-r^2}\right)^2
      =(3+2\sqrt5)^2=29+12\sqrt5\ \in(55,56).
\]
The interval follows, for example, by squaring the bounds
\(2.236<\sqrt5<2.237\). Theorem~\ref{thm:general} gives \(L=56\),
\(n=111\), hence \textbf{444 original Pyramid pairs}. Bounding the two frames separately by
\(\kappa^2\id\) gives \(P\pre(1+\kappa^2)\id/2\).
This gives \(L=112\) and 892 pairs with the same local geometry.
Indeed \(0.8740<\sqrt{3-\sqrt5}<0.8741\) by squaring, yielding
\(14.87<\kappa<14.89\) and \(111<(1+\kappa^2)/2<112\).

The 964-pair calculation used the specific integer Tiles arrays.
The Pyramid numbers use the different Gram spectrum just computed.

\newpage
\section{Relation to earlier results}\label{sec:prior}
\guide{Partial transposition and Bell violation.}Peres \cite{Peres} proved that
separability implies positivity under partial transposition. The
Horodeckis \cite{HHH} showed that this positivity precludes distillation. Bennett et al.\ gave
both resources used above and proved that the normalized complement of an
orthogonal unextendible product basis yields bound entanglement \cite{Tiles}.
Terhal, Doherty and Schwab \cite{TDS} constructed local models for real
UPB examples with two settings per party. Our game uses more settings on both sides. Augusiak et al.\ \cite{Aug} built Bell
inequalities from UPBs with no quantum violation. In our use of a UPB,
its products constrain the kernel of the state. The measurements include
superpositions across slots, and the inequality is the loss bound of
a selection game.

V\'ertesi and Brunner \cite{VB} disproved the bipartite conjecture of Peres \cite{PeresBell}.
Their rank-four two-qutrit example is already invariant under partial
transpose and violates a Bell inequality. Their test has three settings
on one side and two on the other. Gisin, M\'ethot and Scarani
\cite[Theorem~1]{GMS} exclude bipartite pseudo-telepathy with two
inputs on one side, so this test cannot yield a perfect separation.
Corollary~\ref{cor:rank} applies to a power of the V\'ertesi--Brunner state.

Tendick, Kampermann and Bru\ss{} \cite{Tendick} used local filters to
activate Bell nonlocality in a three-qubit bound entangled state. In the selection
game the parties measure the tensor power directly. The form of the
payoff also matters. Faleiro et al.\ \cite{Faleiro} give Bell scenarios
in which a nonlocal correlation wins no game with a deterministic
predicate more often than the classical optimum. Here the predicate
\eqref{eq:win} is fixed by the lists alone.

Singh and Banik \cite{SB} study the geometry and filtering relations of
low-rank PPT examples, including Bell-nonlocal states. Invertible filtering
preserves the product spanning criterion, since a filter \(A\tp B\)
acts on the kernel by \((A^{-1})^*\tp(B^{-1})^*\). Its effect on the
local frame bounds can be substantial.

\guide{Perfect correlations.}The classical obstruction here is the
absence of a global choice in the support, in the sense of Abramsky and
Brandenburger \cite{AB}. The game thus gives bipartite pseudo-telepathy
\cite{BBT}. Liu et al.\ \cite{Liu} give the equivalence with full
nonlocality and all-versus-nothing proofs. Kochen--Specker constructions
also produce bipartite perfect strategies \cite{TC}. Makuta and
Augusiak \cite{MA} prove multipartite full nonlocality for genuinely
entangled stabilizer subspaces, including mixed states. Another relevant example
is Almeida et al.\ \cite{ACSA}, who obtain multipartite full nonlocality using
five Smolin states distributed over the five four-party subsets of five players.
The individual resources are bound entangled. Their combined state allows
distillation between any chosen two parties \cite{SST}. Here a single bipartition
is fixed and all powers remain undistillable. The question of
which \emph{pure} resources suffice for perfect strategies has seen
further developments \cite{Lalonde,Mancinska}. The particular resource
constraint addressed here is bipartite PPT entanglement.

Renner et al.\ \cite[Theorem~2]{Renner} characterize full nonlocality
using antidistinguishability of conditional states and establish
finite-copy activation for pure entangled states. Their Section~VII
identifies extensions to mixed states as a direction for further work.
One can see their exclusion mechanism directly in our construction.
Fix an Alice table using outcomes of positive marginal probability.
Color its image red. An all-blue Alice question is impossible, so
Bob has an all-red question. For each of its outcomes select a matching
Alice question from the table. The corresponding conditional Bob state
assigns probability zero to that outcome, by the collision rule.
Grouping these outcomes by the selected Alice question gives a POVM
excluding the indicated conditional states. In Theorem~\ref{thm:main} the product zeros of a PPT state
supply these exclusions.

\guide{Sensitivity to noise.}Mixing the state with any positive weight of
the maximally mixed state gives a full-rank state. Its support contains
product vectors, so the support argument of Section~\ref{sec:bound}
excludes perfect play against a strict classical gap with any measurements
on any finite power.

\newpage
\section{Lean formalization}\label{sec:certificate}
The companion package uses Lean 4.35.0 and a pinned mathlib revision.
The two proof modules are \Lcode{BoundGame} and \Lcode{PPTGame}.
The statement of the principal result is
\Lcode{PPTGame.SelectionGame.}\allowbreak\Lcode{selection\_bound\_entanglement}.
For a precise comparison, unpack \Lcode{Realizes} and \Lcode{Scored}.
The conclusion gives a density operator on the specified finite space,
both transpose equalities, exclusion from the closed convex hull of
product densities, complete complex positive measurements with rational
entries, rational complex traces, normalized nonsignaling probabilities,
the collision zeros, the conditional and average scores and the classical
bounds. The payoff and alphabet types are fixed before the existential
measurement witnesses. A separate inequality treats all the filtered
outputs and their closure. The companion theorem
\Lcode{exact\_classical} gives the matching deterministic score with any
prescribed exceptional Alice question.

\subsection{Differences between the written and formal proofs}
\guide{The twenty triples.}The formal proof avoids any numerical
eigensolver. For each of the twenty increasing triples on the two sides
it checks duality by Cramer's rule and certifies the rational slack
\(12\id-6F-G\) by the pivot subtraction of
Proposition~\ref{prop:povm}. At each pivot it tests nonnegativity and
after three steps tests that every entry of the residual is zero.
A zero pivot contributes the zero term. The final equality is required.
This finite check uses reduction in the kernel. For intuition the
inequality on an eigenvalue \(x>0\) of \(F\) is
\(6x+x^{-1}\le12\), or \((x-1)^2\le5/6\), precisely the bound of
Lemma~\ref{lem:local}.

The order estimate in Lean follows by a matrix square completion.
If \(X,Y\suc0\), \(XY=YX=\id\), \(ab=6\), \(b>0\) and
\(aX+bY\pre12\id\), put \(t=6-\sqrt{30}\). Expansion gives
\[
 \begin{aligned}
 &b(12\id-aX-bY)+(tX-b\id)Y(tX-b\id)\\
 &\hspace{24mm}=(6-t^2)(b\alpha\id-X).
 \end{aligned}
\]
Indeed \((6-t^2)\alpha=12-2t\), and \(0<t<1\). Both terms on the
left are positive semidefinite. Apply this with
\((X,Y,a,b)=(F,G,6,1)\) and \((G,F,1,6)\). This proves both bounds
in Lemma~\ref{lem:local} without diagonalizing the local matrices.

\guide{Two measurement proofs.}One proof applies Lemma~\ref{lem:cover} using a
prescribed cone for the union of the leaf sets in each selected block,
and the empty set in other blocks. The gain is \(1/121\) at the
selected blocks and zero elsewhere. For each fine outcome choose a
witnessing block and leaf, then sum effects in each fiber of the answer
map. Positivity follows by finite addition and completeness by summing
the fibers. At a collision every pair of fine labels in the corresponding
fibers gives zero by the meeting rule. Empty fibers give zero effects.
The grouped witness need not give the same probabilities on
accepted events as \eqref{eq:strategy}.

A second proof verifies \eqref{eq:strategy} directly. In
\Lcode{PPTGame.Direct}, \Lcode{povm} specifies both measurements,
\Lcode{formula\_perfect} proves their properties and
\Lcode{direct\_separation} gives their separating score.
For block arrays \(X,Y\) let \(F_j\) use \(X\) before \(j\)
and \(Y\) from \(j\) onward. Then
\[
 \bigotimes Y-\bigotimes X
 =\sum_{j=0}^{n-1}\left(\bigotimes F_j-\bigotimes F_{j+1}\right).
\]
Each term inserts \(Y_j-X_j\) between an \(X\) prefix and a \(Y\) suffix.
With \(X=D,\ Y=\id\) this gives the first-occurrence sum of
Proposition~\ref{prop:povm}. With equal distinguished factors and equal
prefixes it gives the positive expansion of the tail difference. This
argument needs no choice of which hit to report.

\guide{Classical randomness.}For each seed the formal proof first fixes
Bob's stochastic table. For each Alice question the score contribution
is a weighted average over answers and is bounded by its largest term
before weighting. Choose a maximizing answer on each question. Then
do the same on Bob's side with Alice's table fixed. The deterministic
bound applies, and integration commutes with the finite score sums
because the products are measurable and bounded by one. There is no
need for a measurable selection of maximizers with respect to the seed.
The explicit kernel assumptions in Lean hold pointwise. With almost-sure
versions, take the finite union of exceptional null sets and replace all
responses there by fixed probability vectors.

\guide{Formal scope.}The declarations
\Lcode{BoundGame.tiles\_perfect} and
\Lcode{BoundGame.exists\_ppt\_perfect} are rational certificates for the
support argument of Section~\ref{sec:support}. The extension proves
their operational interpretations and constructs the quantitative
support and selection games separately. Both proofs for the selection
game use the same rational algebra, the Tiles zeros and the meeting rule.
Only the grouped proof uses the covering identity. Neither
derives a fixed referee from qualitative existence.

For distillation the formal conclusion is the real-part trace inequality
for a closure of concrete matrices built from the normalized arrays, with
a ratio bound for positive trace and exclusion of the singlet. The
operational identification in Section~\ref{sec:bound}, the general and Pyramid
results in Section~\ref{sec:general}, and the literature comparison
are mathematical text outside these Lean declarations. The code
evaluating individual events is an independent arithmetic check.
No claim about a measurement is justified solely by sampled events.

\subsection{Two checks of the explicit formula}\label{sec:checks}
\guide{A singular residual.}On Alice's side choose the triple \(014\)
at every node of a selected tree. Write \(r=\sqrt{5/6}\) and
\(l=1-r,\ h=1+r\). Then \(F\) has three distinct eigenvalues \(l,1,h\).
Here the subtree choices are constant, so in the usual slot order
\(F_*=F\tp F\tp F^{-1}\tp F^{-1}\). Its largest eigenvalue is
\(h^2/l^2=M\) and its smallest is \(l^2/h^2=M^{-1}\), each simple.
On an eigenspace of eigenvalue \(x\), \(P\) acts by
\((x+x^{-1}+2)/4\). This equals \(121\) precisely at the two endpoints
since \(x^2-482x+1=0\) has roots \(M,M^{-1}\).
Consequently \(D\) has rank \(81-2=79\).
Thus the constant in Lemma~\ref{lem:split} is attained within the
displayed family. Inverting every residual would fail. The argument
uses no such inversion and implies no lower bound on copies for other
strategies.

\guide{A win of probability zero.}Number the answers lexicographically
starting at zero, so the number of \((i,d_0,d_1,d_2,d_3)\) is
\(81i+27d_0+9d_1+3d_2+d_3\). Give both parties blocks \(0\) through
\(120\) with the triple \(012\) at every node. Answer numbers \(2\) and
\(11\) specify words \(0002\) and \(0102\) in the first block.
The referee accepts. In the expansion into rows and columns, the
row-zero and column-zero terms meet at slot \(00\), and row one
and column zero meet at \(10\), each with letter \(0\). Row one
and column one meet at \(11\) with letter \(2\). For the remaining
combination, row zero and column one, examine slot \(11\) again.
The dual of \(u_2\) in the basis \((e_0,e_0-e_1,e_2)\) is \(e_2=u_2\).
Thus even the free factor of Alice's row-zero term at \(11\) pairs with
Bob's \(v_2\) to give a kernel product. Every signed combination in
\eqref{eq:strategy} gives zero joint probability. This explicitly
distinguishes the position rule from a support predicate.

\subsection*{Author contributions and AI use}
Lucas Huff directed the research. OpenAI models, including GPT-6.3 Astra,
were used in mathematical discovery, proof development,
Lean formalization, computational verification and manuscript preparation.
The accompanying verification report specifies the scope of the
machine-checked results.

\clearpage
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\preprintrefs
\bibitem{VB}
T. V\'ertesi and N. Brunner.
Disproving the Peres conjecture by showing Bell nonlocality from bound entanglement.
\href{https://doi.org/10.1038/ncomms6297}
{\emph{Nature Communications} \textbf{5}, 5297 (2014)}.
\refpaper{1405.4502}{.}

\bibitem{HHH}
M. Horodecki, P. Horodecki and R. Horodecki.
Mixed-state entanglement and distillation: Is there a \textquotedblleft bound\textquotedblright{} entanglement in nature?
\emph{Phys. Rev. Lett.} \textbf{80}, 5239 (1998).
\refpaper{quant-ph/9801069}{.}

\bibitem{Tiles}
C. H. Bennett, D. P. DiVincenzo, T. Mor, P. W. Shor, J. A. Smolin and B. M. Terhal.
Unextendible product bases and bound entanglement.
\emph{Phys. Rev. Lett.} \textbf{82}, 5385 (1999).
\refpaper{quant-ph/9808030}{.}

\bibitem{LOCC}
E. Chitambar, D. Leung, L. Man\v{c}inska, M. Ozols and A. Winter.
Everything you always wanted to know about LOCC (but were afraid to ask).
\emph{Commun. Math. Phys.} \textbf{328}, 303--326 (2014).
\refpaper{1210.4583}{.}

\bibitem{Liu}
Y. Liu, H. Y. Chung, E. Zambrini Cruzeiro, J. R. Gonzales-Ureta,
R. Ramanathan and A. Cabello.
Equivalence between face nonsignaling correlations, full nonlocality,
all-versus-nothing proofs, and pseudotelepathy.
\emph{Phys. Rev. Research} \textbf{6}, L042035 (2024).
\refpaper{2310.10600}{.}

\bibitem{Chen}
L. Chen and D. Z. Djokovi\'c. Description of rank four PPT entangled states of two qutrits.
\emph{J. Math. Phys.} \textbf{52}, 122203 (2011).
\refpaper{1105.3142}{, version 2.}

\bibitem{Peres}
A. Peres. Separability criterion for density matrices.
\emph{Phys. Rev. Lett.} \textbf{77}, 1413 (1996).
\refpaper{quant-ph/9604005}{.}

\bibitem{TDS}
B. M. Terhal, A. C. Doherty and D. Schwab.
Local hidden variable theories for quantum states.
\emph{Phys. Rev. Lett.} \textbf{90}, 157903 (2003).
\refpaper{quant-ph/0210053}{.}

\bibitem{Aug}
R. Augusiak, J. Stasi\'nska, C. Hadley, J. K. Korbicz, M. Lewenstein and A. Ac\'in.
Bell inequalities with no quantum violation and unextendible product bases.
\emph{Phys. Rev. Lett.} \textbf{107}, 070401 (2011).
\refpaper{1101.4893}{.}

\bibitem{PeresBell}
A. Peres. All the Bell inequalities.
\emph{Found. Phys.} \textbf{29}, 589--614 (1999).
\refpaper{quant-ph/9807017}{.}

\bibitem{GMS}
N. Gisin, A. A. M\'ethot and V. Scarani.
Pseudo-telepathy: Input cardinality and Bell-type inequalities.
\emph{Int. J. Quantum Inf.} \textbf{5},
525--534 (2007). \refpaper{quant-ph/0610175}{.}

\bibitem{Tendick}
L. Tendick, H. Kampermann and D. Bru\ss.
Activation of nonlocality in bound entanglement.
\href{https://doi.org/10.1103/PhysRevLett.124.050401}
{\emph{Phys. Rev. Lett.} \textbf{124}, 050401 (2020)}.
\refpaper{1904.07899}{.}

\bibitem{Faleiro}
R. Faleiro, L. E. A. Porto, M. T. Quintino and F. Hirsch.
Bell nonlocality does not imply violation of nonlocal games.
\refpaper{2610.06799}{ (2026).}

\bibitem{SB}
G. Singh and M. Banik.
On the structure of low-rank PPT entangled states violating Peres conjecture.
\refpaper{2610.19905}{ (2026).}

\bibitem{AB}
S. Abramsky and A. Brandenburger.
The sheaf-theoretic structure of non-locality and contextuality.
\emph{New J. Phys.} \textbf{13}, 113036 (2011).
\refpaper{1102.0264}{.}

\bibitem{BBT}
G. Brassard, A. Broadbent and A. Tapp.
Quantum pseudo-telepathy. \emph{Found. Phys.}
\textbf{35}, 1877--1907 (2005). \refpaper{quant-ph/0407221}{.}

\bibitem{TC}
S. Trandafir and A. Cabello.
Optimal conversion of Kochen--Specker sets into bipartite perfect quantum strategies.
\emph{Phys. Rev. A} \textbf{111}, 022408 (2025).
\refpaper{2410.17470}{.}

\bibitem{MA}
O. Makuta and R. Augusiak.
All genuinely entangled stabilizer subspaces are multipartite fully nonlocal.
\emph{npj Quantum Information} \textbf{11}, 144 (2025).
\refpaper{2312.08757}{.}

\bibitem{ACSA}
M. L. Almeida, D. Cavalcanti, V. Scarani and A. Ac\'in.
Multipartite fully nonlocal quantum states.
\emph{Phys. Rev. A} \textbf{81}, 052111 (2010).
\refpaper{0911.3559}{.}

\bibitem{SST}
P. W. Shor, J. A. Smolin and A. V. Thapliyal.
Superactivation of bound entanglement.
\emph{Phys. Rev. Lett.} \textbf{90}, 107901 (2003).
\refpaper{quant-ph/0005117}{.}

\bibitem{Lalonde}
O. Lalonde.
Maximally entangled states are not complete for pseudo-telepathy.
\refpaper{2608.05378}{ (2026).}

\bibitem{Mancinska}
L. Man\v{c}inska.
The right entanglement for perfect nonlocality and zero-error communication.
\refpaper{2610.06512}{ (2026).}

\bibitem{Renner}
M. J. Renner, E. P. Lobo, A. Konderak, R. Augusiak and A. Ac\'in.
All pure entangled states can lead to fully nonlocal correlations.
\refpaper{2604.26605}{ (2026).}
\end{thebibliography}
\end{document}